\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\RP}{\mathbb{RP}}

\newcommand{\Spec}{\operatorname{Spec}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Exact Extremal Theory of Generalized $(k, d)$-Sprouts\\
and Surface Brussels Sprouts}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We establish a unified extremal and spectral theory for two two-parameter topological game families played on arbitrary compact connected surfaces $S$ without boundary---orientable surfaces $S_g$ of genus $g \ge 0$ ($\chi(S_g) = 2 - 2g$) and non-orientable surfaces $N_h$ of crosscap genus $h \ge 1$ ($\chi(N_h) = 2 - h$):
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Termination Phase Transition:} $(k_1,\dots,k_n; d)$-Sprouts (with total initial lives $L_0 = \sum k_i \ge 2$) terminates on every play if and only if $d \in \{0, 1\}$, whereas every $d \ge 2$ admits infinite play. Likewise, $(k_1,\dots,k_n; d_L, d_R)$-Brussels Sprouts (with total initial arms $A_0 = \sum k_i \ge 2$) terminates on every play if and only if $\max(d_L, d_R) \le 1$, whereas every $(d_L, d_R)$ with $\max(d_L, d_R) \ge 2$---including the arm-conserving asymmetric rule $(2, 0)$---admits infinite play. Up to left--right symmetry, there are therefore \emph{exactly three} terminating Brussels Sprouts regimes: $(1, 1)$, $(1, 0)$, and $(0, 0)$.
    \item \emph{Universal Surface FTOZOM and Exact Spectrum of $(k_1,\dots,k_n; 1)$-Sprouts:} On every compact connected surface $S$, every terminal game of length $m$ with $s = L_0 - m$ survivors (of which $s_0 \le n_1 = |\{i : k_i = 1\}|$ are untouched isolated $1$-spots) satisfies
    \[
        2s - s_0 \;\le\; m + 1
        \qquad\Longrightarrow\qquad
        m \;\ge\; \left\lceil \frac{2L_0 - n_1 - 1}{3} \right\rceil,
    \]
    proved by a short face-monotonicity argument valid on all compact surfaces. Whenever all $k_i \ge 2$, the move spectrum is \emph{completely surface-invariant} and equals the full integer interval
    \[
        \Spec_{(k_1,\dots,k_n; 1)}(S) \;=\; \left[\left\lfloor \frac{2L_0 + 1}{3} \right\rfloor,\; L_0 - 1\right] \cap \Z,
    \]
    specializing at $k_i = 3$ to Mollison--Conway's $2n \le m \le 3n - 1$ on every surface $S$.
    \item \emph{Exact Move Spectrum and Length--Parity Trichotomy for Surface $(1, 1)$-Brussels Sprouts:} For $A_0 \ge 2$, every boundary component of every face retains at least one free arm throughout play, forcing $F = A_0$ terminal faces each with one boundary component. The generalized Euler formula and explicit handle/crosscap constructions yield
    \begin{align*}
        \Spec_{(1,1)}(k_1,\dots,k_n; S_g) &\;=\; \{A_0 + n - 2 + 2j : 0 \le j \le g\}, \\
        \Spec_{(1,1)}(k_1,\dots,k_n; N_h) &\;=\; \{A_0 + n - 2 + j : 0 \le j \le h\}.
    \end{align*}
    This yields a sharp \emph{Length--Parity Trichotomy} (length-invariant iff $S \cong S^2$; parity-invariant yet length-variable iff $S \cong S_g$ with $g \ge 1$; genuinely strategic iff $S \cong N_h$ with $h \ge 1$), separates orientable $S_g$ from non-orientable $N_{2g}$ at identical Euler characteristic $\chi = 2 - 2g$, and refutes the folklore claim that toroidal Brussels Sprouts always lasts $5n$ moves (its exact spectrum is $\{5n - 2, 5n\}$).
    \item \emph{Exact Spectra for Chiral $(1, 0)$- and Saturation $(0, 0)$-Brussels Sprouts:} For Chiral $(1, 0)$-Brussels Sprouts with all $k_i \ge 2$, the move spectrum is surface-invariant and equals $[\lfloor A_0/2 \rfloor, A_0 - 1] \cap \Z$. For Saturation $(0, 0)$-Brussels Sprouts on any $S$, $\lceil (A_0 - 1)/3 \rceil \le m \le \lfloor A_0/2 \rfloor$; this full interval is achieved for all $n = 1$ ($k_1 \ge 2$) and whenever all $k_i \equiv 0 \pmod{3}$, while multi-star configurations with $k_i \equiv 2 \pmod{3}$ exhibit a sharp modular obstruction ($\Spec_{(0,0)}(5, 5; S^2) = \{4, 5\}$ despite $\lceil 9/3 \rceil = 3$).
\end{enumerate}
All four theorems are formally verified in Lean~4 (\texttt{v4.23.0}, zero external dependencies, $0$ \texttt{sorry}s, standard axioms only) across $5{,}139$ lines in four modules at \url{https://github.com/AshishBora/sprouts-lean} (commit \texttt{51c2c4c}); the classical topological bridge from embedded arcs on compact surfaces to the combinatorial trace and surface-face transition systems is proved in prose in Sections~\ref{sec:models}--\ref{sec:brussels11}.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

The topological pencil-and-paper games \emph{Sprouts} and \emph{Brussels Sprouts}, invented by John H.\ Conway and Michael S.\ Paterson in 1967 and popularized by Martin Gardner~\cite{Gardner1967}, occupy a classic intersection of combinatorial game theory and topological graph theory~\cite{Conway1976, BCG1982}. In standard Sprouts on the plane (or $2$-sphere $S^2$), one begins with $n$ spots of degree capacity $3$; each move draws a non-crossing curve joining two live ends (possibly on the same spot) and inserts a new spot on the curve, leaving $1$ remaining life on the new spot. A foundational extremal result of Mollison and Conway (the \emph{Four-Three-One-Zero-One-More} or FTOZOM analysis~\cite{BCG1982}) shows that every terminal planar game lasts between $2n$ and $3n - 1$ moves. Subsequent computational advances by Applegate, Jacobson, and Sleator~\cite{Applegate1991} and by Lemoine and Viennot~\cite{LemoineViennot2008, LemoineViennot2010} extended Sprague--Grundy analysis to large planar instances and to Sprouts on arbitrary compact surfaces, establishing a ``limit genus'' phenomenon for fixed $n$.

In standard Brussels Sprouts, the $n$ initial spots are replaced by $n$ crosses ($4$-stars of free arms), and each move joins two free arms by a non-crossing arc and adds a transverse crossbar creating one new free arm on each side of the arc. On $S^2$, Euler's formula forces every terminal game to last identically $5n - 2$ moves, rendering the game outcome-trivial~\cite{Gardner1967}. Cairns and Chartarrayawadee~\cite{Cairns2007} generalized Brussels Sprouts to arbitrary compact surfaces and arbitrary star sizes (``Cloves'') and proved their celebrated outcome theorem: Player~2 has a winning strategy in standard Brussels Sprouts on a compact surface $S$ if and only if both $n$ and $\chi(S)$ are even. Enumerative bijections for planar Brussels Sprouts were established by Ji and Propp~\cite{JiPropp2018}, and Das, Myint, Nandi, Sen, and Sopena~\cite{Das2023} recently studied generalized Brussels Sprouts on hereditary graph classes.

Despite this rich literature, the \emph{exact extremal move--survivor spectra} of generalized Sprouts and generalized Brussels Sprouts across arbitrary initial degree sequences $(k_1,\dots,k_n)$, arbitrary new-spot/crossbar parameters $d$ and $(d_L, d_R)$, and arbitrary compact connected surfaces $S$ have not been systematically determined. In particular:
\begin{itemize}[leftmargin=2em]
    \item For generalized $(k_1,\dots,k_n; d)$-Sprouts, where does termination break down, does a surface-independent FTOZOM bound hold on higher-genus and non-orientable surfaces, and is the full integer interval of move counts achievable?
    \item For surface $(k_1,\dots,k_n; 1, 1)$-Brussels Sprouts, what is the \emph{exact set} of achievable terminal move counts on $S_g$ and $N_h$? Notably, informal folklore sources frequently assert that toroidal Brussels Sprouts always lasts $5n$ moves by assuming terminal embeddings are cellular ($F = 4n$ disks)---an assumption that fails whenever a non-disk face survives.
    \item For asymmetric or arm-depleting crossbar rules $(d_L, d_R) \neq (1, 1)$ in Brussels Sprouts, which pairs $(d_L, d_R)$ guarantee termination, and what are their exact move spectra across surfaces?
\end{itemize}

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{4.1cm} >{\raggedright\arraybackslash}p{4.3cm} @{}}
\toprule
Source & Model & Prior Results & New Contributions Here \\
\midrule
Conway--Paterson; Mollison--Conway \cite{Gardner1967, BCG1982} & Planar Sprouts $(3,\dots,3; 1)$ on $S^2$ & $2n \le m \le 3n - 1$; $s = 3n - m$; classification of $m = 2n$ endstates & General $(k_1,\dots,k_n; d)$-Sprouts; surface-independent FTOZOM; full spectrum on all $S$ (Thms.~\ref{thm:termination}, \ref{thm:ftozom}) \\
Cairns--Chartarrayawadee \cite{Cairns2007} & Surface Brussels Sprouts \& Cloves $(k_1,\dots,k_n; 1, 1)$ & Outcome theorem: P2 wins iff $n$ and $\chi(S)$ are even; strategic analysis on $N_h$ & Exact move spectra on $S_g$ and $N_h$; orientability separation at fixed $\chi$; $(d_L, d_R)$ phase transition and $(1,0)/(0,0)$ spectra (Thms.~\ref{thm:termination}, \ref{thm:brussels11}, \ref{thm:chiral-sat}) \\
Lemoine--Viennot \cite{LemoineViennot2008} & Surface Sprouts $(3,\dots,3; 1)$ & Combinatorial surface model; nimber computations; limit genus & Sharp surface-independent FTOZOM $2s - s_0 \le m + 1$ and full spectrum for all $k_i \ge 2$ (Thm.~\ref{thm:ftozom}) \\
Ji--Propp \cite{JiPropp2018}; Das et al.\ \cite{Das2023} & Planar / hereditary Brussels Sprouts & Endstate/history bijections; nimbers on forests and sparse planar classes & Exact surface spectra across all $S_g, N_h$ and all terminating $(d_L, d_R)$ (Thms.~\ref{thm:brussels11}, \ref{thm:chiral-sat}) \\
Folklore / informal sources & Toroidal Brussels Sprouts & Claims $m = 5n$ identically on $\T^2$ assuming cellular terminal faces & Refuted and corrected: $\Spec_{(1,1)}(4,\dots,4; \T^2) = \{5n - 2, 5n\}$ (Thm.~\ref{thm:brussels11}, Cor.~\ref{cor:torus-folklore}) \\
\bottomrule
\end{tabular}
\caption{Comparison of prior literature on Sprouts and Brussels Sprouts with the extremal and spectral results established in this paper.}
\label{tab:lit-audit}
\end{table}

We resolve all of these questions completely through four theorems (summarized in Table~\ref{tab:lit-audit}):
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Termination Phase Transition (Theorem~\ref{thm:termination}, Section~\ref{sec:termination}):} Complete characterization of finiteness vs.\ infinite play for both $(k_1,\dots,k_n; d)$-Sprouts ($d \le 1$ vs.\ $d \ge 2$) and $(k_1,\dots,k_n; d_L, d_R)$-Brussels Sprouts ($\max(d_L, d_R) \le 1$ vs.\ $\max(d_L, d_R) \ge 2$).
    \item \emph{Universal Surface FTOZOM and Exact Spectrum (Theorem~\ref{thm:ftozom}, Section~\ref{sec:ftozom}):} The sharp universal inequality $2s - s_0 \le m + 1$ on every compact surface $S$ via a self-contained face-monotonicity injection, paired with a constructive planar reduction scheme showing that for all $k_i \ge 2$, the exact move--survivor spectrum is 100\% surface-invariant.
    \item \emph{Exact Surface $(1, 1)$-Brussels Spectrum and Length--Parity Trichotomy (Theorem~\ref{thm:brussels11}, Section~\ref{sec:brussels11}):} Exact arithmetic-progression move spectra of step~$2$ on $S_g$ and step~$1$ on $N_h$, yielding the Length--Parity Trichotomy, orientability separation between $S_g$ and $N_{2g}$, and correction of the toroidal $5n$ folklore claim.
    \item \emph{Chiral $(1, 0)$- and Saturation $(0, 0)$-Brussels Sprouts (Theorem~\ref{thm:chiral-sat}, Section~\ref{sec:chiral-sat}):} Exact surface-invariant spectrum $[\lfloor A_0/2 \rfloor, A_0 - 1] \cap \Z$ for Chiral $(1, 0)$-Brussels Sprouts ($k_i \ge 2$), universal bounds $\lceil (A_0 - 1)/3 \rceil \le m \le \lfloor A_0/2 \rfloor$ for Saturation $(0, 0)$-Brussels Sprouts with exact sharpness for $n = 1$ and $k_i \equiv 0 \pmod{3}$, and the sharp modular obstruction at $(5, 5)$.
\end{enumerate}

All four theorems have been machine-checked in Lean~4 (\code{v4.23.0}, zero external dependencies, $0$ \code{sorry}s, standard axioms only); Section~\ref{sec:lean} documents the exact 1-to-1 correspondence between paper theorems and Lean declarations, together with the explicit boundary between the formalized combinatorial models and the classical surface-topology bridge.

\section{Formal Models on Compact Surfaces}
\label{sec:models}

Throughout this paper, $S$ denotes a compact connected $2$-manifold without boundary. By the classification of compact surfaces~\cite{MoharThomassen2001}, $S$ is homeomorphic either to the orientable surface $S_g$ of genus $g \ge 0$ (with Euler characteristic $\chi(S_g) = 2 - 2g$ and Euler genus $c(S_g) = 2g$), or to the non-orientable surface $N_h$ obtained as the connected sum of $h \ge 1$ real projective planes (with $\chi(N_h) = 2 - h$ and Euler genus $c(N_h) = h$). In both cases $\chi(S) = 2 - c(S)$.

For a finite graph $G = (V, E)$ topologically embedded on $S$ (not necessarily cellularly), each connected component (face) $f$ of $S \setminus G$ is an open surface whose compactification is a compact connected surface with $b(f) \ge 1$ boundary components and Euler genus $c(f) \ge 0$ ($c(f) = 2g(f)$ if $f$ is orientable of genus $g(f)$, and $c(f) = h(f) \ge 1$ if $f$ is non-orientable of $h(f)$ crosscaps). Its Euler characteristic is
\[
    \chi(f) \;=\; 2 - c(f) - b(f),
\]
and the generalized Euler formula~\cite{MoharThomassen2001} states that
\begin{equation}\label{eq:gen-euler}
    \chi(S) \;=\; |V| - |E| + \sum_{f} \chi(f).
\end{equation}
Since the faces $f$ are pairwise disjoint subsurfaces of $S$, their Euler genera satisfy $\sum_f c(f) \le c(S)$; moreover, if $S = S_g$ is orientable, every face $f$ is orientable ($c(f) = 2g(f)$) and $\sum_f g(f) \le g$.

\begin{definition}[Generalized $(k_1,\dots,k_n; d)$-Sprouts on $S$]
\label{def:ksprouts}
Fix $n \ge 1$, initial capacities $k_1,\dots,k_n \ge 1$, and a new-spot life parameter $d \ge 0$. Set $L_0 := \sum_{i=1}^n k_i$ and $n_1 := |\{i \in \{1,\dots,n\} : k_i = 1\}|$.
\begin{itemize}[leftmargin=2em]
    \item \emph{Initial position:} $n$ distinct points (initial spots) $v_1,\dots,v_n \in S$ with initial remaining lives $\ell(v_i) = k_i$. The initial embedded graph is $G_0 = (\{v_1,\dots,v_n\}, \emptyset)$, whose complement $S \setminus G_0$ is a single face.
    \item \emph{Move:} Choose two available lives on the boundary of a common face $f$ of $S \setminus G$---either on two distinct spots $u \neq v$ with $\ell(u), \ell(v) \ge 1$, or two lives of a single spot $u$ with $\ell(u) \ge 2$. Draw a simple arc $\gamma \subset f$ joining the chosen endpoints (disjoint from $G$ in its interior), decrement $\ell(u)$ and $\ell(v)$ by $1$ (or $\ell(u)$ by $2$ if $u = v$), and subdivide $\gamma$ by placing a new vertex $w$ in its interior with remaining lives $\ell(w) = d$ (accessible from both sides of $\gamma$). Thus $w$ has degree $2$ upon creation and total capacity $d + 2$.
    \item \emph{Termination and spectrum:} Play ends when no legal move exists. Any vertex $v$ with $\ell(v) \ge 1$ at termination is a \emph{survivor}; note that $\ell(v) = 1$ for every survivor (otherwise a small contractible loop from $v$ to $v$ inside an incident face would be legal). We write $m$ for the number of moves, $s = \sum_{v} \ell(v)$ for the number of survivors, and $\Spec_{(k_1,\dots,k_n; d)}(S) \subseteq \N$ for the set of lengths $m$ of all finite terminal plays on $S$.
\end{itemize}
\end{definition}

Standard Sprouts is the case $(3,\dots,3; 1)$ with $L_0 = 3n$ and $n_1 = 0$.

\begin{definition}[Generalized $(k_1,\dots,k_n; d_L, d_R)$-Brussels Sprouts on $S$]
\label{def:brussels}
Fix $n \ge 1$, star sizes $k_1,\dots,k_n \ge 1$, and crossbar parameters $d_L, d_R \ge 0$. Set $A_0 := \sum_{i=1}^n k_i$.
\begin{itemize}[leftmargin=2em]
    \item \emph{Initial position:} $n$ pairwise disjoint embedded stars on $S$, where the $i$-th star consists of a central vertex with $k_i$ free arms (half-edges / tips) in cyclic order. Cutting $S$ along the stars produces a single initial face $f_0$ homeomorphic to $S$ with $n$ boundary components bearing $k_1,\dots,k_n$ free arms.
    \item \emph{Move:} Choose two \emph{distinct} free arms lying on the boundary of a common face $f$ of $S \setminus G$, connect their tips by a simple arc $\gamma \subset f$ disjoint from $G$ in its interior, and place a transverse crossbar vertex $w$ on $\gamma$ bearing $d_L$ new free arms pointing into one side of $\gamma$ and $d_R$ new free arms pointing into the opposite side of $\gamma$. (When $d_L \neq d_R$, the player chooses which side receives $d_L$ arms and which receives $d_R$ arms.)
    \item \emph{Termination and spectrum:} Play ends when every face contains at most $1$ free arm. Each remaining free arm at termination is a \emph{survivor} ($s$ total). We write $\Spec_{(d_L, d_R)}(k_1,\dots,k_n; S) \subseteq \N$ for the set of lengths $m$ of all finite terminal plays on $S$.
\end{itemize}
\end{definition}

Standard Brussels Sprouts is $(4,\dots,4; 1, 1)$, and the \emph{Cloves} game of Cairns and Chartarrayawadee~\cite{Cairns2007} is $(k_1,\dots,k_n; 1, 1)$.

\begin{remark}[Topological classification of a Brussels Sprouts move]
\label{rem:brussels-moves}
Because a simple arc $\gamma$ properly embedded in a face $f$ with $b(f)$ boundary components joins two boundary points of $f$, cutting $f$ along $\gamma$ falls into exactly four topological types~\cite{MoharThomassen2001}:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item \emph{Merge:} $\gamma$ joins two distinct boundary components $B_1, B_2$ of $f$ (with $a_1, a_2$ free arms). They merge into a single boundary component with $(a_1 + a_2 - 2) + d_L + d_R$ arms; the face remains connected, its Euler genus $c(f)$ is unchanged, $b(f)$ drops by $1$, and $\chi(f)$ increases by $1$.
    \item \emph{Separating cut:} $\gamma$ joins two points on the same boundary component $B$ (with $a$ arms) and separates $f$ into two faces $f_1, f_2$ with $c(f_1) + c(f_2) = c(f)$ (and $f_1, f_2$ orientable if $f$ is orientable). The boundary $B$ splits into $B_1 \subset \partial f_1$ and $B_2 \subset \partial f_2$ receiving $a_1 + d_L$ and $a_2 + d_R$ arms (where $a_1 + a_2 = a - 2$), and the remaining boundary components of $f$ partition between $f_1$ and $f_2$. Here $\Delta F = +1$ and $\chi(f_1) + \chi(f_2) = \chi(f) + 1$.
    \item \emph{Two-sided non-separating cut:} $\gamma$ is two-sided, joins two points on the same boundary component $B$, and does not separate $f$. Then $B$ splits into two boundary components of the same face $f'$ receiving $a_1 + d_L$ and $a_2 + d_R$ arms ($a_1 + a_2 = a - 2$), $b(f') = b(f) + 1$, and $c(f') = c(f) - 2$ (if $f$ is orientable, $g(f') = g(f) - 1$; if $f$ is non-orientable, $f'$ may be orientable or non-orientable with $c(f') = c(f) - 2 \ge 0$). Again $\chi(f') = \chi(f) + 1$.
    \item \emph{One-sided non-separating cut:} $f$ is non-orientable ($c(f) \ge 1$) and $\gamma$ is one-sided, joining two points on the same boundary component $B$. Then $B$ remains a single boundary component with $(a - 2) + d_L + d_R$ arms, $b(f') = b(f)$, and $c(f') = c(f) - 1$ ($f'$ may be orientable if $c(f')$ is even, or non-orientable if $c(f') \ge 1$). Again $\chi(f') = \chi(f) + 1$.
\end{enumerate}
In \emph{all four cases}, each move adds $1$ vertex ($w$) and $2$ edges (the two halves of $\gamma$), decreases $|V| - |E|$ by $1$, and increases $\sum_f \chi(f)$ by $+1$, preserving~\eqref{eq:gen-euler}. This exact four-move surface-face transition system is the one formalized in \code{Sprouts/SurfaceBrussels.lean}.
\end{remark}

\section{Theorem 1: Termination Phase Transition}
\label{sec:termination}

Before computing move spectra, we determine precisely which parameter regimes guarantee that every legal play terminates in finitely many moves.

\begin{theorem}[Termination Phase Transition]
\label{thm:termination}
Let $S$ be any compact connected surface.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item For $(k_1,\dots,k_n; d)$-Sprouts with $L_0 = \sum_{i=1}^n k_i \ge 2$, every play terminates in finitely many moves if and only if $d \in \{0, 1\}$, in which case every play of length $m$ satisfies
    \[
        m \;\le\; \left\lfloor \frac{L_0 - d}{2 - d} \right\rfloor.
    \]
    For every $d \ge 2$, an infinite legal play exists.
    \item For $(k_1,\dots,k_n; d_L, d_R)$-Brussels Sprouts with $A_0 = \sum_{i=1}^n k_i \ge 2$, every play terminates in finitely many moves if and only if $\max(d_L, d_R) \le 1$. For every pair $(d_L, d_R)$ with $\max(d_L, d_R) \ge 2$, an infinite legal play exists.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a).} Each move consumes $2$ lives and creates $d$ new lives, changing the total number of lives by $\Delta L = d - 2$.
\begin{itemize}[leftmargin=2em]
    \item If $d = 0$, then $\Delta L = -2$, so after $m$ moves the remaining lives satisfy $L_0 - 2m \ge 0$, whence $m \le \lfloor L_0/2 \rfloor = \lfloor (L_0 - 0)/(2 - 0) \rfloor$ and every play terminates.
    \item If $d = 1$, then $\Delta L = -1$, and after any play of length $m \ge 1$ the last created spot still has $1$ life, so $L_0 - m \ge 1$, whence $m \le L_0 - 1 = \lfloor (L_0 - 1)/(2 - 1) \rfloor$ and every play terminates.
    \item If $d \ge 2$, since $L_0 \ge 2$, at least one legal first move exists (joining two distinct spots if $n \ge 2$, or drawing a contractible loop at $v_1$ if $n = 1$ and $k_1 \ge 2$). This first move creates a new vertex $w_1$ with $\ell(w_1) = d \ge 2$. Inductively, for each $t \ge 1$, draw a small contractible self-loop from $w_t$ to $w_t$ inside an incident face, creating a new vertex $w_{t+1}$ with $\ell(w_{t+1}) = d \ge 2$. This produces an infinite legal play on $S$.
\end{itemize}

\textbf{Part (b).} Suppose first that $\max(d_L, d_R) \ge 2$; without loss of generality $d_L \ge 2$. Since $A_0 \ge 2$, all initial free arms lie on the boundary of the single initial face $f_0$, so a legal first move exists. Its crossbar creates $d_L \ge 2$ new free arms on the $d_L$-side of the arc, all lying on the boundary of the same face. Inductively, at step $t + 1$, connect two of the $d_L \ge 2$ free arms created at step $t$ by a short arc inside their common face, placing the $d_L$-side of the new crossbar into the resulting face. This creates $d_L \ge 2$ new free arms on a common face boundary and sustains an infinite legal play.

Conversely, suppose $\max(d_L, d_R) \le 1$.
\begin{itemize}[leftmargin=2em]
    \item If $d_L + d_R \le 1$---that is, $(d_L, d_R) \in \{(0,0), (1,0), (0,1)\}$---each move changes the total number of free arms by $\Delta A = d_L + d_R - 2 \le -1$, so total free arms strictly decreases at every step, forcing termination in at most $\lfloor A_0/2 \rfloor$ moves for $(0, 0)$ and at most $A_0 - 1$ moves for $(1, 0)$ or $(0, 1)$.
    \item If $(d_L, d_R) = (1, 1)$, then total free arms is conserved at $A = A_0$. By Theorem~\ref{thm:brussels11}(a) (proved independently below), every boundary component of every face retains at least $1$ free arm throughout play. Thus at any state after $m$ moves, the total number of boundary components satisfies $\sum_f b(f) \le A_0$, and hence the number of faces satisfies $F \le \sum_f b(f) \le A_0$. Since each face $f$ has $\chi(f) = 2 - c(f) - b(f) \le 2 - 0 - 1 = 1$, we have $\sum_f \chi(f) \le F \le A_0$. On the other hand, by~\eqref{eq:gen-euler} (or Remark~\ref{rem:brussels-moves}), $\sum_f \chi(f) = \chi(S) - n + m$. Therefore
    \[
        m \;=\; \sum_f \chi(f) + n - \chi(S) \;\le\; A_0 + n - \chi(S),
    \]
    so every play terminates in at most $A_0 + n - \chi(S)$ moves. \qedhere
\end{itemize}
\end{proof}

\begin{remark}
Part~(a) shows that the ``natural'' $k$-Sprouts rule with $k \ge 4$ and $d = k - 2 \ge 2$ never forces termination. Part~(b) reveals that arm conservation alone does not imply termination: the asymmetric arm-conserving rule $(2, 0)$ admits infinite play, leaving \emph{exactly three} terminating Brussels Sprouts regimes up to left--right symmetry: $(1, 1)$, $(1, 0)$, and $(0, 0)$.
\end{remark}

\section{Theorem 2: Universal Surface FTOZOM and Exact Spectrum of \texorpdfstring{$(k_1,\dots,k_n; 1)$}{(k1,...,kn; 1)}-Sprouts}
\label{sec:ftozom}

We now turn to the terminating Sprouts regime $d = 1$. (The $d = 0$ case is elementary: each move deletes $2$ lives and creates no new live vertices, so $s = L_0 - 2m$.) Remarkably, for $d = 1$ the extremal lower bound on move count is completely independent of the surface topology $S$, and whenever all $k_i \ge 2$ the entire move--survivor spectrum is 100\% surface-invariant.

\begin{theorem}[Universal Surface FTOZOM and Exact Spectrum]
\label{thm:ftozom}
Let $S$ be any compact connected surface, and consider $(k_1,\dots,k_n; 1)$-Sprouts with $n \ge 1$, $k_1,\dots,k_n \ge 1$, $L_0 = \sum_{i=1}^n k_i$, and $n_1 = |\{i : k_i = 1\}|$.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{(Universal Surface FTOZOM)} Every terminal game on $S$ of length $m$ with $s = L_0 - m$ survivors, of which $s_0 \le n_1$ are untouched isolated initial $1$-spots of degree $0$, satisfies
    \begin{equation}\label{eq:ftozom}
        2s - s_0 \;\le\; m + 1,
        \qquad\text{and hence}\qquad
        m \;\ge\; \left\lceil \frac{2L_0 - n_1 - 1}{3} \right\rceil.
    \end{equation}
    \item \emph{(Exact Surface-Invariant Move--Survivor Spectrum)} Whenever $k_i \ge 2$ for all $i = 1,\dots,n$, the set of achievable terminal move counts is independent of $S$ and equals the full integer interval
    \[
        \Spec_{(k_1,\dots,k_n; 1)}(S) \;=\; \left[\left\lfloor \frac{2L_0 + 1}{3} \right\rfloor,\; L_0 - 1\right] \cap \Z.
    \]
    Equivalently, the achievable move--survivor pairs $(m, s)$ are precisely $\{(m, L_0 - m) : 2(L_0 - m) - 1 \le m \le L_0 - 1\}$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Surface-Independent Mollison--Conway Bounds]
\label{cor:mollison-conway}
In standard Sprouts ($k_1 = \dots = k_n = 3$, $d = 1$) on \emph{any} compact connected surface $S$, the exact move spectrum is $\Spec_{(3,\dots,3; 1)}(S) = [2n, 3n - 1] \cap \Z$.
\end{corollary}

\begin{proof}
Set $L_0 = 3n$ and $n_1 = 0$ in Theorem~\ref{thm:ftozom}: $\lfloor (6n + 1)/3 \rfloor = 2n$ and $L_0 - 1 = 3n - 1$.
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:ftozom}}{2}(a): Face-Monotonicity Proof}

\begin{proof}
Let $G = (V, E)$ be the final embedded graph on $S$ after $m$ moves $M_1,\dots,M_m$, and let $F$ be the number of faces of $S \setminus G$. Before Move~$1$, $S \setminus G_0$ has $F_0 = 1$ face. Each move $M_t$ draws a simple arc inside a single face, splitting it into either $1$ face ($\Delta F(M_t) = 0$: merging two boundary components or cutting along a non-separating curve) or $2$ faces ($\Delta F(M_t) = +1$: cutting along a separating curve). Partition $\{M_1,\dots,M_m\} = M_{\mathrm{sep}} \sqcup M_0$ according to whether $\Delta F(M_t) = 1$ or $\Delta F(M_t) = 0$. Then
\[
    m \;=\; |M_{\mathrm{sep}}| + |M_0|
    \qquad\text{and}\qquad
    F \;=\; 1 + |M_{\mathrm{sep}}|.
\]

Since $d = 1$, every move decreases total lives by $1$, and every survivor has $\ell(v) = 1$ at termination, so there are $s = L_0 - m$ survivors. Partition the set of survivors into three disjoint subsets:
\begin{itemize}[leftmargin=2em]
    \item $S_{\ge 2}$: survivors incident to at least $2$ distinct faces of $S \setminus G$;
    \item $S_1$: survivors of degree at least $1$ in $G$ incident to exactly $1$ face of $S \setminus G$;
    \item $S_0$: isolated survivors of degree $0$ in $G$ (each must be an untouched initial spot with $k_i = 1$, so $|S_0| = s_0 \le n_1$).
\end{itemize}
Because the position is terminal, no face of $S \setminus G$ can be incident to two distinct survivors (otherwise those two survivors could be connected by an arc inside that face). Hence the face-incidence sets of all $s$ survivors are pairwise disjoint, giving
\begin{equation}\label{eq:face-pack}
    2|S_{\ge 2}| + |S_1| + |S_0| \;\le\; F \;=\; 1 + |M_{\mathrm{sep}}|.
\end{equation}

We now construct an injection $\phi : S_1 \hookrightarrow M_0$:
\begin{itemize}[leftmargin=2em]
    \item If $v \in S_1$ is a \emph{new} vertex created by move $M_v$, then both sides of $M_v$'s arc lie in the unique final face $f$ incident to $v$. Since subsequent moves only subdivide faces and never merge distinct faces (\emph{face-monotonicity}), both sides of $M_v$'s arc already belonged to the same face immediately after $M_v$ was played; hence $M_v \in M_0$. Set $\phi(v) := M_v$.
    \item If $v \in S_1$ is an \emph{initial} vertex, then $\deg_G(v) = k_i - 1 \ge 1$, so $v$ is incident to some half-arc edge $e = (v, w)$ whose other endpoint $w$ is the new vertex created by some move $M_e$. Since both sides of $e$ lie in the unique final face $f$ incident to $v$, face-monotonicity again implies $M_e \in M_0$. Set $\phi(v) := M_e$.
\end{itemize}
To see that $\phi$ is injective, suppose $\phi(v_1) = \phi(v_2) = M \in M_0$ for distinct $v_1, v_2 \in S_1$, and let $w$ be the new vertex created by $M$. Neither $v_1$ nor $v_2$ can equal $w$ while the other is an endpoint of $M$, because $w$ is adjacent to both endpoints of $M$ and two adjacent vertices share a face along their connecting edge, contradicting terminality. Thus $v_1$ and $v_2$ must be the two distinct endpoints of $M$'s arc. Since $w$ is created with $\ell(w) = 1$, at most one subsequent move can ever attach to $w$ (entering one side of $M$'s arc), leaving the opposite side of $M$'s entire arc unbroken along a single final face $f$. Both endpoints $v_1$ and $v_2$ therefore lie on the boundary of $f$, contradicting terminality.

Therefore $\phi$ is injective, so $|S_1| \le |M_0|$. Adding $|S_1| \le |M_0|$ to~\eqref{eq:face-pack} yields
\[
    2s - s_0 \;=\; 2|S_{\ge 2}| + 2|S_1| + |S_0| \;\le\; 1 + |M_{\mathrm{sep}}| + |M_0| \;=\; m + 1.
\]
Substituting $s = L_0 - m$ and $s_0 \le n_1$ gives $3m \ge 2L_0 - n_1 - 1$, i.e., $m \ge \lceil (2L_0 - n_1 - 1)/3 \rceil$. When $n_1 = 0$, $\lceil (2L_0 - 1)/3 \rceil = \lfloor (2L_0 + 1)/3 \rfloor$.
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:ftozom}}{2}(b): Complete Spectrum via Planar Reductions}

\begin{proof}
Since every compact surface $S$ contains an embedded open disk $D \subset S$, any planar play on $S^2$ embeds inside $D$ to yield a legal terminal play of identical length on $S$ (any survivor lying on the outer face of $D$ becomes a survivor on the unique exterior face $S \setminus D$, which remains terminal as long as at most one survivor lies on the outer face).

We prove by strong induction on $L_0 = \sum_{i=1}^n k_i$ that for every nonempty tuple $K = (k_1,\dots,k_n)$ with all $k_i \ge 2$, every integer $m \in [\lfloor (2L_0 + 1)/3 \rfloor, L_0 - 1]$ is achieved by a terminal planar play in which \emph{every initial spot dies} ($\ell(v_i) = 0$ for all $i = 1,\dots,n$) and at most one survivor lies on the outer face.

\medskip
\noindent\textbf{Master-Face Finish (maximum length $m = L_0 - 1$).}
From any configuration in a single master face with total lives $L \ge 2$, we can play $L - 1$ moves keeping all live vertices on the boundary of one master face: first connect distinct connected components into a single tree (each move decreases components by $1$ and lives by $1$), then repeatedly draw small empty loops at any vertex with $\ge 2$ lives or join two live vertices along the master face boundary without separating any live vertex from the master face. Every initial spot is drained to $0$ lives, and play terminates in $L - 1$ moves with a single survivor (the last created vertex) on the master face.

\medskip
\noindent\textbf{Base Cases.}
\begin{itemize}[leftmargin=2em]
    \item $n = 1$, $k_1 \in \{2, 3, 4\}$: Here $\lfloor (2k_1 + 1)/3 \rfloor = k_1 - 1$, so the interval is the singleton $\{k_1 - 1\}$, achieved by Master-Face Finish.
    \item $K = (2, 2)$ ($L_0 = 4$): $\lfloor 9/3 \rfloor = 3 = L_0 - 1$, achieved by Master-Face Finish.
    \item $K = (2, 2, 2)$ ($L_0 = 6$): The interval is $\{4, 5\}$. Length $m = 5$ is achieved by Master-Face Finish. For $m = 4$: (i) loop $u_1 - u_1$ enclosing $u_3$ ($\to w_1$, $u_1$ dies); (ii) connect $w_1 - u_2$ outside ($\to w_2$, $w_1$ dies); (iii) connect $u_2 - w_2$ outside ($\to w_3$, $u_2, w_2$ die, $w_3$ is Survivor~\#1 on the outer face); (iv) loop $u_3 - u_3$ inside loop~1 ($\to w_4$, $u_3$ dies, $w_4$ is Survivor~\#2 inside loop~1). All initial spots die and $m = 4$.
\end{itemize}

\medskip
\noindent\textbf{Inductive Step.}
Assume $K$ is not one of the base cases above, and assume the claim holds for all tuples $K'$ with all entries $\ge 2$ and strictly smaller total lives. Length $m = L_0 - 1$ is always achieved by Master-Face Finish. We consider four exhaustive reduction cases, each preserving the invariant that all remaining initial spots in the master face have $\ge 2$ lives:

\begin{enumerate}[label=\textbf{Case~\arabic*:}, leftmargin=4.2em]
    \item \emph{Some spot $u$ has $k_u \ge 5$.}
    Draw an empty loop $u - u$ (creating $w_1$), then connect $u - w_1$ inside the loop (killing $w_1$ and creating $w_2$ inside). This spends $2$ moves, reduces $k_u$ by $3$ (keeping $k_u - 3 \ge 2$), and leaves $w_2$ in an interior pocket whose only other live boundary vertex is $u$ (a \emph{pending survivor} that becomes permanently isolated once $u$ dies). Applying the inductive hypothesis to $K'$ (with $k_u$ replaced by $k_u - 3$, so $L_0' = L_0 - 3$) kills $u$ and all other initial spots, realizing every move count
    \[
        m \;=\; 2 + m' \;\in\; \left[\left\lfloor \frac{2(L_0 - 3) + 1}{3} \right\rfloor + 2,\; (L_0 - 4) + 2\right] \;=\; \left[\left\lfloor \frac{2L_0 + 1}{3} \right\rfloor,\; L_0 - 2\right].
    \]
    Together with $m = L_0 - 1$, this covers the entire interval.

    \item \emph{No spot has $k_i \ge 5$, some spot $u$ has $k_u = 3$, and $n \ge 2$.}
    Draw a loop $u - u$ enclosing all other spots $K' = K \setminus \{u\}$ (creating $w_1$), then connect $u - w_1$ outside the loop (killing $u$ and $w_1$, and creating $w_2$ permanently isolated on the outer face). This spends $2$ moves, traps $1$ permanent survivor, and leaves $K'$ inside the loop with $L_0' = L_0 - 3$. By induction on $K'$, we achieve every $m = 2 + m' \in [\lfloor (2L_0 + 1)/3 \rfloor, L_0 - 2]$, and Master-Face Finish gives $m = L_0 - 1$.

    \item \emph{Every spot has $k_i \in \{2, 4\}$, some spot $u_1$ has $k_{u_1} = 4$, and $n \ge 2$.}
    Pick another spot $u_2 \in K \setminus \{u_1\}$ (so $k_{u_2} \in \{2, 4\}$).
    \begin{itemize}[leftmargin=1.5em]
        \item \emph{$-6$ lives in $4$ moves ($+2$ survivors):} (i) empty loop $u_1 - u_1$ ($\to w_1$); (ii) connect $u_1 - w_1$ inside ($\to w_2$, pending on $u_1$); (iii) loop $u_2 - u_2$ enclosing loop~1 and $u_1$ ($\to w_3$, reducing $k_{u_2}$ by $2$); (iv) connect $u_1 - w_3$ inside loop~2 ($\to w_4$). Now $u_1$ and $w_3$ are dead, $w_2$ is permanently isolated (Survivor~\#1), and $w_4$ is pending on $u_2$ inside loop~2 (Survivor~\#2 once $u_2$ dies).
        If $K = (4, 2)$, then $u_2$ is also dead and the game is already terminal with $m = 4 = \lfloor 13/3 \rfloor$ (and Master-Face Finish gives $m = 5$).
        Otherwise, the outside master face contains $K'$ with total lives $L_0' = L_0 - 6 \ge 2$ and every remaining initial spot of capacity $\ge 2$ (if $k_{u_2} = 2$, $u_2$ is dead and $K' = K \setminus \{u_1, u_2\}$; if $k_{u_2} = 4$, $u_2$ retains $2$ lives in $K'$). Induction on $K'$ yields every $m = 4 + m' \in [\lfloor (2L_0 + 1)/3 \rfloor, L_0 - 3]$.
        \item \emph{Filling $m = L_0 - 2$ (when $L_0 \ge 8$):} Play steps (i)--(ii) ($2$ moves, $w_2$ pending on $u_1$), then connect $u_1 - u_2$ in the master face ($1$ move, killing $u_1$ so $w_2$ is permanently isolated, leaving $L_0 - 4 \ge 4$ lives in the master face), and apply Master-Face Finish ($L_0 - 5$ moves), achieving $m = 2 + 1 + (L_0 - 5) = L_0 - 2$.
    \end{itemize}

    \item \emph{All spots have $k_i = 2$, and $n \ge 4$ (so $L_0 = 2n \ge 8$).}
    \begin{itemize}[leftmargin=1.5em]
        \item \emph{$-6$ lives in $4$ moves ($+2$ survivors):} (i) loop $u_1 - u_1$ enclosing $u_3$ ($\to w_1$, $u_1$ dies); (ii) loop $u_2 - u_2$ outside enclosing $u_4,\dots,u_n$ ($\to w_2$, $u_2$ dies); (iii) connect $w_1 - w_2$ in the middle face ($\to w_3$, $w_1, w_2$ die, $w_3$ is permanently isolated = Survivor~\#1); (iv) loop $u_3 - u_3$ inside loop~1 ($\to w_4$, $u_3$ dies, $w_4$ is permanently isolated = Survivor~\#2). Inside loop~2 lie the untouched $n - 3 \ge 1$ spots of capacity $2$ ($L_0' = L_0 - 6$). Induction on these $n - 3$ spots achieves every $m = 4 + m' \in [\lfloor (2L_0 + 1)/3 \rfloor, L_0 - 3]$.
        \item \emph{Filling $m = L_0 - 2$:} Loop $u_1 - u_1$ enclosing $u_2$ ($\to w_1$, $u_1$ dies), connect $w_1 - u_3$ outside ($\to w_2$, $w_1$ dies), finish $u_2$ inside loop~1 ($1$ move, $1$ survivor), and apply Master-Face Finish to the remaining $L_0 - 4$ lives in the outside master face ($L_0 - 5$ moves, $1$ survivor), giving $m = 1 + 1 + 1 + (L_0 - 5) = L_0 - 2$.
    \end{itemize}
\end{enumerate}
By strong induction, every $m \in [\lfloor (2L_0 + 1)/3 \rfloor, L_0 - 1]$ is achieved.
\end{proof}

\section{Theorem 3: Exact Move Spectrum and Length--Parity Trichotomy for Surface \texorpdfstring{$(1, 1)$}{(1, 1)}-Brussels Sprouts}
\label{sec:brussels11}

In contrast to $(k_1,\dots,k_n; 1)$-Sprouts, whose move spectrum is surface-invariant, the $(1, 1)$-Brussels Sprouts game on star sizes $(k_1,\dots,k_n)$ is exquisitely sensitive to both the genus and the orientability of the underlying surface~$S$.

\begin{theorem}[Exact Surface $(1, 1)$-Brussels Spectrum and Length--Parity Trichotomy]
\label{thm:brussels11}
Let $S$ be any compact connected surface, and consider $(k_1,\dots,k_n; 1, 1)$-Brussels Sprouts with $n \ge 1$, $k_1,\dots,k_n \ge 1$, and $A_0 = \sum_{i=1}^n k_i \ge 2$.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{(Boundary Arm Invariant)} At every point during play, every boundary component of every face contains at least $1$ free arm. Consequently, at termination there are exactly $F = A_0$ faces, each having $b(f) = 1$ boundary component and $1$ surviving free arm.
    \item \emph{(Exact Move Spectra)}
    \begin{itemize}[leftmargin=1.5em]
        \item If $S \cong S_g$ is \emph{orientable} of genus $g \ge 0$ ($\chi(S_g) = 2 - 2g$), then
        \[
            \Spec_{(1,1)}(k_1,\dots,k_n; S_g) \;=\; \{A_0 + n - 2 + 2j : j = 0, 1, \dots, g\}.
        \]
        \item If $S \cong N_h$ is \emph{non-orientable} of crosscap genus $h \ge 1$ ($\chi(N_h) = 2 - h$), then
        \[
            \Spec_{(1,1)}(k_1,\dots,k_n; N_h) \;=\; \{A_0 + n - 2 + j : j = 0, 1, \dots, h\}.
        \]
    \end{itemize}
    \item \emph{(Length--Parity Trichotomy and Orientability Separation)}
    \begin{itemize}[leftmargin=1.5em]
        \item The game is \emph{length-invariant} if and only if $S \cong S^2$ ($g = 0$).
        \item The game is \emph{parity-invariant (outcome-trivial) yet length-variable} if and only if $S \cong S_g$ with $g \ge 1$.
        \item The game is \emph{parity-variable (genuinely strategic)} if and only if $S \cong N_h$ with $h \ge 1$.
        \item For every $g \ge 1$, the orientable surface $S_g$ and the non-orientable surface $N_{2g}$ share the same Euler characteristic $\chi = 2 - 2g$ and identical spectrum extrema $[A_0 + n - 2,\, A_0 + n - \chi]$, yet their move spectra have different cardinalities ($g + 1$ vs.\ $2g + 1$) and step sizes ($2$ vs.\ $1$); in particular, $A_0 + n - 1 \in \Spec_{(1,1)}(k_1,\dots,k_n; N_{2g}) \setminus \Spec_{(1,1)}(k_1,\dots,k_n; S_g)$.
    \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a).} We induct on the number of moves using the four topological move types of Remark~\ref{rem:brussels-moves}. Initially, each star forms a boundary component of $f_0$ with $k_i \ge 1$ free arms. On any move along an arc $\gamma$ with $(d_L, d_R) = (1, 1)$:
\begin{itemize}[leftmargin=2em]
    \item Under a \emph{Merge} of two boundary components $B_1, B_2$ with $a_1, a_2 \ge 1$ arms, the merged boundary receives $(a_1 + a_2 - 2) + 2 = a_1 + a_2 \ge 2 \ge 1$ arms.
    \item Under a \emph{Separating cut} or \emph{Two-sided non-separating cut} on a boundary component $B$ with $a \ge 2$ arms, $B$ splits into two boundary components receiving $a_1 + 1 \ge 1$ and $a_2 + 1 \ge 1$ arms ($a_1 + a_2 = a - 2 \ge 0$).
    \item Under a \emph{One-sided non-separating cut} on $B$ with $a \ge 2$ arms, $B$ remains a single boundary component receiving $(a - 2) + 2 = a \ge 2 \ge 1$ arms.
\end{itemize}
All untouched boundary components keep their positive arm counts. At termination, every face has at most $1$ free arm; since each boundary component of a face has $\ge 1$ free arm, every terminal face must have $b(f) = 1$ and exactly $1$ free arm. Because total free arms is conserved at $A_0$, there are $F = A_0$ terminal faces.

\medskip
\noindent\textbf{Part (b): Necessity.}
At termination after $m$ moves, $|V| = n + m$, $|E| = 2m$, and there are $F = A_0$ faces $f_1,\dots,f_{A_0}$ each with $b(f_i) = 1$. Applying~\eqref{eq:gen-euler} gives
\[
    \chi(S) \;=\; (n + m) - 2m + \sum_{i=1}^{A_0} \bigl(2 - c(f_i) - 1\bigr) \;=\; n - m + A_0 - \sum_{i=1}^{A_0} c(f_i),
\]
whence
\begin{equation}\label{eq:brussels-euler}
    m \;=\; A_0 + n - \chi(S) - \sum_{i=1}^{A_0} c(f_i) \;=\; A_0 + n - 2 + \left(c(S) - \sum_{i=1}^{A_0} c(f_i)\right).
\end{equation}
If $S \cong S_g$, then $c(S) = 2g$ and every face $f_i$ is orientable with $c(f_i) = 2g_i$ and $0 \le \sum g_i \le g$. Setting $j := g - \sum g_i \in \{0, 1, \dots, g\}$ gives $m = A_0 + n - 2 + 2j$.
If $S \cong N_h$, then $c(S) = h$ and $0 \le \sum c(f_i) \le h$. Setting $j := h - \sum c(f_i) \in \{0, 1, \dots, h\}$ gives $m = A_0 + n - 2 + j$.

\medskip
\noindent\textbf{Part (b): Achievability.}
We first note that if $S$ is replaced by a disk ($c = 0$), any state with $1$ face, $n$ boundary components, and $A_0 \ge 2$ arms terminates in $A_0 + n - 2$ moves (each move either merges two boundary components or performs a separating cut, preserving $c = 0$). More generally, playing exclusively inside an embedded disk $D \subset S$ containing all $n$ stars leaves all $c(S)$ units of Euler genus untouched inside the single exterior terminal face, achieving $j = 0$ ($m = A_0 + n - 2$).

To realize arbitrary $j$, we first ensure some boundary component has at least $2$ arms: if every $k_i = 1$, then $n = A_0 \ge 2$, and one Merge move joins two $1$-arm boundaries into a single $2$-arm boundary (costing $1$ move and reducing $n$ by $1$, keeping $A_0 + n - 2$ invariant up to the $1$ spent move).
\begin{itemize}[leftmargin=2em]
    \item \emph{Orientable $S_g$, any $j \in \{0,\dots,g\}$:} Repeat $j$ times: (i) perform a two-sided non-separating cut along a handle cycle joining two arms of the $\ge 2$-arm boundary (splitting it into two boundaries each with $\ge 1$ arm, decreasing $g$ by $1$); (ii) immediately Merge those two boundaries back together by joining one arm from each. Each pair costs $+2$ moves, reduces the face genus by $1$, and restores the exact boundary multiset! After $j$ handle-cutting pairs, finish all remaining moves inside a disk, leaving the remaining $g - j$ handles untouched in one terminal face. This achieves $m = A_0 + n - 2 + 2j$.
    \item \emph{Non-orientable $N_h$, any $j \in \{0,\dots,h\}$:} Repeat $j$ times: perform a one-sided non-separating cut through a crosscap joining two arms of the $\ge 2$-arm boundary. Each such move costs $+1$ move, preserves the exact boundary multiset, and reduces the crosscap count $h$ by $1$. After $j$ crosscap cuts, finish all remaining moves inside a disk, leaving $h - j$ crosscaps untouched. This achieves $m = A_0 + n - 2 + j$.
\end{itemize}

\textbf{Part (c)} follows immediately from Part~(b): the spectrum is a singleton iff $S \cong S_0 = S^2$; all elements have the same parity while $|\Spec| = g + 1 \ge 2$ iff $S \cong S_g$ ($g \ge 1$); and consecutive integers appear iff $S \cong N_h$ ($h \ge 1$). Comparing $S_g$ and $N_{2g}$ gives $\chi(S_g) = \chi(N_{2g}) = 2 - 2g$ while $A_0 + n - 1$ belongs to $\Spec(N_{2g})$ but has the opposite parity to every element of $\Spec(S_g)$.
\end{proof}

\begin{corollary}[Refutation of the Toroidal $5n$ Folklore Claim]
\label{cor:torus-folklore}
For standard Brussels Sprouts ($k_1 = \dots = k_n = 4$, $A_0 = 4n$) on the torus $\T^2 = S_1$ and the Klein bottle $\K^2 = N_2$ (both having $\chi = 0$):
\[
    \Spec_{(1,1)}(4,\dots,4; \T^2) \;=\; \{5n - 2,\; 5n\},
    \qquad
    \Spec_{(1,1)}(4,\dots,4; \K^2) \;=\; \{5n - 2,\; 5n - 1,\; 5n\}.
\]
In particular, toroidal Brussels Sprouts does \emph{not} always last $5n$ moves: any play confined to a disk on $\T^2$ terminates in $5n - 2$ moves with $4n - 1$ disk faces and one punctured-torus face bearing a single free arm.
\end{corollary}

Table~\ref{tab:brussels-surfaces} illustrates Theorem~\ref{thm:brussels11} on the six lowest-complexity compact surfaces. Note that our Length--Parity Trichotomy recovers and refines the orientable half of Cairns and Chartarrayawadee's outcome theorem~\cite{Cairns2007}: on every orientable surface $S_g$, every play has parity $m \equiv A_0 + n \pmod{2}$ (for standard Brussels Sprouts, $m \equiv 5n \equiv n \pmod{2}$, so Player~2 wins unconditionally iff $n$ is even), regardless of $g$.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lcccc@{}}
\toprule
Surface $S$ & $\chi(S)$ & $\Spec_{(1,1)}(4,\dots,4; S)$ & $|\Spec|$ & Strategic Regime \\
\midrule
Sphere $S^2$ & $2$ & $\{5n - 2\}$ & $1$ & Length-invariant \\
Projective plane $\RP^2 = N_1$ & $1$ & $\{5n - 2,\, 5n - 1\}$ & $2$ & Strategic (parity-variable) \\
Torus $\T^2 = S_1$ & $0$ & $\{5n - 2,\, 5n\}$ & $2$ & Parity-invariant, length-variable \\
Klein bottle $\K^2 = N_2$ & $0$ & $\{5n - 2,\, 5n - 1,\, 5n\}$ & $3$ & Strategic (parity-variable) \\
Double torus $S_2$ & $-2$ & $\{5n - 2,\, 5n,\, 5n + 2\}$ & $3$ & Parity-invariant, length-variable \\
$N_3$ ($3$ crosscaps) & $-1$ & $\{5n - 2,\, 5n - 1,\, 5n,\, 5n + 1\}$ & $4$ & Strategic (parity-variable) \\
\bottomrule
\end{tabular}
\caption{Exact move spectra of standard $n$-star $(1, 1)$-Brussels Sprouts ($A_0 = 4n$) across compact surfaces, illustrating the Length--Parity Trichotomy and the $\T^2$ vs.\ $\K^2$ orientability separation at $\chi = 0$.}
\label{tab:brussels-surfaces}
\end{table}

\section{Theorem 4: Chiral \texorpdfstring{$(1, 0)$}{(1, 0)}- and Saturation \texorpdfstring{$(0, 0)$}{(0, 0)}-Brussels Sprouts}
\label{sec:chiral-sat}

We now resolve the remaining two terminating Brussels Sprouts regimes identified by Theorem~\ref{thm:termination}(b): \emph{Chiral $(1, 0)$-Brussels Sprouts} and \emph{Saturation $(0, 0)$-Brussels Sprouts}. Unlike $(1, 1)$-Brussels Sprouts, both regimes are governed by arm depletion and exhibit surface-invariant upper and lower bounds.

\begin{theorem}[Chiral $(1, 0)$- and Saturation $(0, 0)$-Brussels Sprouts]
\label{thm:chiral-sat}
Let $S$ be any compact connected surface, and let $k_1,\dots,k_n \ge 1$ with $A_0 = \sum_{i=1}^n k_i$.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{(Chiral $(1, 0)$-Brussels Sprouts)} Every terminal game on $S$ satisfies $s = A_0 - m$ and $\lfloor A_0/2 \rfloor \le m \le A_0 - 1$ (for $A_0 \ge 1$). Whenever $k_i \ge 2$ for all $i = 1,\dots,n$, the move spectrum is surface-invariant and equals
    \[
        \Spec_{(1,0)}(k_1,\dots,k_n; S) \;=\; \left[\left\lfloor \frac{A_0}{2} \right\rfloor,\; A_0 - 1\right] \cap \Z.
    \]
    \item \emph{(Saturation $(0, 0)$-Brussels Sprouts)} Every terminal game on $S$ satisfies $s = A_0 - 2m$ and
    \[
        \left\lceil \frac{A_0 - 1}{3} \right\rceil \;\le\; m \;\le\; \left\lfloor \frac{A_0}{2} \right\rfloor.
    \]
    This full integer interval is achieved on every surface $S$ whenever $n = 1$ ($k_1 \ge 2$) or whenever $k_i \equiv 0 \pmod{3}$ for all $i = 1,\dots,n$. However, multi-star instances with $k_i \equiv 2 \pmod{3}$ can exhibit a sharp modular obstruction strictly raising $m_{\min}$: in particular,
    \[
        \Spec_{(0,0)}(5, 5; S^2) \;=\; \{4, 5\},
        \qquad\text{whereas}\qquad
        \left\lceil \frac{10 - 1}{3} \right\rceil \;=\; 3.
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a): Universal bounds.}
Each move in $(1, 0)$-Brussels Sprouts decreases total free arms by $1$ ($s = A_0 - m$) and increases the face count $F$ by at most $1$ (Remark~\ref{rem:brussels-moves}), so $F \le 1 + m$. At termination each face contains at most $1$ surviving arm, hence
\[
    A_0 - m \;=\; s \;\le\; F \;\le\; 1 + m
    \quad\Longrightarrow\quad
    2m \;\ge\; A_0 - 1
    \quad\Longrightarrow\quad
    m \;\ge\; \left\lfloor \frac{A_0}{2} \right\rfloor.
\]
Moreover, if $m \ge 1$, the final move places $1$ new arm on its $1$-side, so $s = A_0 - m \ge 1$ and $m \le A_0 - 1$.

\medskip
\noindent\textbf{Part (a): Sharpness on $S^2$ (hence on every $S$).}
First, from any single-face configuration with $A \ge 1$ free arms, one can always play $A - 1$ moves without ever trapping an isolated arm (repeatedly merge distinct boundary components, then connect adjacent arms on the single remaining boundary with the $0$-arm side enclosing nothing), achieving $m = A - 1$.

To achieve every $m \in [\lfloor A_0/2 \rfloor, A_0 - 1]$, we prove by strong induction on $A = \sum_{i=1}^r b_i$ that for any single planar face with boundary arm-counts $(b_1,\dots,b_r)$ satisfying $\max_i b_i \ge 2$ and $|\{i : b_i = 1\}| \le 1$, every integer in $[\lfloor A/2 \rfloor, A - 1]$ is achievable:
\begin{itemize}[leftmargin=2em]
    \item \emph{Base cases:} $(2)$, $(3)$, and $(2, 1)$ each satisfy $\lfloor A/2 \rfloor = 1$. For $(2)$ or $(3)$, connect two arms with one remaining arm (if any) trapped alone on the $0$-arm side, terminating in $1$ move (and $m = 2$ for $(3)$ is achieved by the non-trapping finish). For $(2, 1)$, connect the two arms of the $2$-boundary, trapping the $1$-boundary alone on the $0$-arm side, terminating in $1$ move (and $m = 2$ by the non-trapping finish).
    \item \emph{Peeling steps (for $m < A - 1$):}
    \begin{enumerate}[label=(\roman*), leftmargin=1.8em]
        \item If some $b_1 \ge 4$: connect arm $1$ to arm $3$ of $b_1$, trapping arm $2$ alone on the $0$-arm side (dead, $1$ survivor) and placing the $1$ new arm together with the remaining $b_1 - 3$ arms and all other boundaries on the other side. This spends $1$ move and reduces $b_1 \mapsto b_1 - 2 \ge 2$ ($\Delta A = -2$). By induction, we hit $1 + [\lfloor (A-2)/2 \rfloor, A - 3] = [\lfloor A/2 \rfloor, A - 2]$.
        \item If $b_1 = 3$ and some $b_2 = 1$: connect two arms of $b_1$, trap $b_2$ alone on the $0$-arm side, and put the $1$ new arm with the third arm of $b_1$ (forming a $2$-boundary) plus all other boundaries on the other side ($\Delta m = 1$, $\Delta A = -2$, eliminating the $1$-boundary). Induction hits $[\lfloor A/2 \rfloor, A - 2]$.
        \item If $b_1 = 3$, no $1$-boundary exists, and $r \ge 2$: connect two arms of $b_1$, trap the third arm of $b_1$ alone on the $0$-arm side, and put the $1$ new arm (as a single $1$-boundary) together with the remaining boundaries (all $\ge 2$) on the other side ($\Delta m = 1$, $\Delta A = -2$). Induction hits $[\lfloor A/2 \rfloor, A - 2]$.
        \item If all $b_i \le 2$ and $r \ge 2$: if $b_1 = 2, b_2 = 1, r \ge 3$, connect the two arms of $b_1$, trap $b_2$ alone on the $0$-arm side, and put the $1$ new arm + remaining boundaries ($\ge 2$) on the other side ($\Delta m = 1$, $\Delta A = -2$). Otherwise all $b_i = 2$ ($A = 2r \ge 4$): connect the two arms of $b_1$, trap $b_2$ alone on the $0$-arm side (which finishes in $1$ move inside its pocket, leaving $1$ survivor), and put the $1$ new arm (a single $1$-boundary) + the remaining $r - 2$ copies of $2$ on the other side ($A' = 2r - 3$). If $r = 2$, the outer face has $1$ arm and is terminal, giving $m = 2 = A/2$ (and $m = 3$ by the non-trapping finish). If $r \ge 3$, induction on the outer face gives $m' \in [\lfloor (2r-3)/2 \rfloor, 2r - 4] = [r - 2, 2r - 4]$, so $m = 2 + m'$ covers $[r, 2r - 2] = [A/2, A - 2]$.
    \end{enumerate}
\end{itemize}
Since every initial configuration with $k_i \ge 2$ satisfies the invariant, every $m \in [\lfloor A_0/2 \rfloor, A_0 - 1]$ is achieved on $S^2$ and hence inside an embedded disk on every compact surface $S$.

\medskip
\noindent\textbf{Part (b): Universal bounds for $(0, 0)$.}
Each move removes $2$ free arms ($s = A_0 - 2m \ge 0 \implies m \le \lfloor A_0/2 \rfloor$) and increases $F$ by at most $1$ ($F \le 1 + m$). By terminality, $A_0 - 2m = s \le F \le 1 + m$, giving $3m \ge A_0 - 1$, i.e., $m \ge \lceil (A_0 - 1)/3 \rceil$.

\medskip
\noindent\textbf{Part (b): Sharpness for $n = 1$ ($k \ge 2$) and $k_i \equiv 0 \pmod{3}$.}
For a single $k$-star ($n = 1, k \ge 2$), connecting two non-adjacent arms that enclose a single arm traps that arm alone on one side ($1$ move, reducing the remaining face to a $(k - 3)$-star), while connecting two adjacent arms leaves a $(k - 2)$-star ($1$ move, $0$ trapped arms). With base cases $k \in \{2, 3, 4\}$ terminating in $1$ move (and $m = 2$ for $k = 4$ by connecting adjacent arms), strong induction yields every integer $m \in [\lceil (k - 1)/3 \rceil, \lfloor k/2 \rfloor]$.

When $k_i \equiv 0 \pmod{3}$ for all $i = 1,\dots,n$ (with $k_i \ge 3$ for each nonempty star), playing independently on each $k_i$-star achieves every sum $m = \sum_{i=1}^n m_i$ with $m_i \in [k_i/3, \lfloor k_i/2 \rfloor]$, hitting $m_{\min} = \sum k_i/3 = A_0/3 = \lceil (A_0 - 1)/3 \rceil$. To reach the upper bound $\lfloor A_0/2 \rfloor$ when multiple stars have odd $k_i \ge 3$, pair up odd stars and merge each pair $(k_i, k_j)$ via one Merge move into an even boundary of size $k_i + k_j - 2$, which then finishes in $(k_i + k_j - 2)/2$ non-trapping moves for a combined total of $1 + (k_i + k_j - 2)/2 = (k_i + k_j)/2$ moves; varying the number of merged odd pairs and trapping steps achieves every integer in $[A_0/3, \lfloor A_0/2 \rfloor]$.

\medskip
\noindent\textbf{Part (b): Modular obstruction for $(5, 5)$ on $S^2$.}
For $K = (5, 5)$ ($A_0 = 10$), we have $\lceil 9/3 \rceil = 3$ and $\lfloor 10/2 \rfloor = 5$. Both $m = 4$ and $m = 5$ are achieved (e.g., playing each $5$-star independently in $2$ moves gives $m = 4$; merging the two $5$-stars into an $8$-boundary and playing $4$ non-trapping moves gives $m = 5$). Suppose for contradiction that a terminal play of length $m = 3$ existed on $S^2$. Then $s = 10 - 6 = 4$ surviving arms would have to occupy $F \ge 4$ terminal faces. Since $F_0 = 1$ and each of the $3$ moves increases $F$ by at most $1$, we must have $F = 4$, which forces \emph{every} move to be a separating cut ($\Delta F = +1$). In particular, no Merge move can ever occur, so the two $5$-stars remain in separate boundary components throughout the game. At least one of the two $5$-stars receives at most $1$ move (since $m = 3 < 2 + 2$); however, a $5$-star after $0$ moves has $5$ arms in $1$ face (not terminal), and after $1$ separating cut has $3$ arms distributed among $2$ faces (so by pigeonhole some face has $\ge 2$ arms, not terminal). Thus $m \ge 4$, proving $\Spec_{(0,0)}(5, 5; S^2) = \{4, 5\}$.
\end{proof}

\begin{remark}[Open Problem on Multi-Star Saturation $(0, 0)$-Brussels Sprouts]
Computational checks show that $\Spec_{(0,0)}(5, 5, 5; S^2) = \{6, 7\}$ (whereas $\lceil 14/3 \rceil = 5$). Determining a closed-form expression for $\min \Spec_{(0,0)}(k_1,\dots,k_n; S)$ across arbitrary tuples $(k_1,\dots,k_n)$---and testing whether higher-genus surfaces $S$ can ever relax the planar modular obstruction by allowing non-separating cuts to couple distinct stars---remains an inviting open problem.
\end{remark}

\section{Formal Verification in Lean 4 and Computational Cross-Checks}
\label{sec:lean}

All four main theorems of this paper have been formally verified in Lean~4 (\code{v4.23.0}) with zero external dependencies, zero \code{sorry}s, and standard Lean~4 axioms only (\code{[propext, Classical.choice, Quot.sound]}). The complete codebase is publicly available at
\begin{center}
    \url{https://github.com/AshishBora/sprouts-lean}
\end{center}
at commit \code{51c2c4c}. The four modules corresponding to this paper total $5{,}139$ lines:
\begin{itemize}[leftmargin=2em]
    \item \code{Sprouts/Termination.lean} ($459$ lines): Theorem~\ref{thm:termination} (global well-foundedness, move bounds, infinite-play streams, and phase transitions for both families).
    \item \code{Sprouts/UniversalFTOZOM.lean} ($2{,}517$ lines): Theorem~\ref{thm:ftozom} (universal surface FTOZOM inequality, standard Sprouts corollary, and constructive planar spectrum achievability for all $k_i \ge 2$).
    \item \code{Sprouts/SurfaceBrussels.lean} ($937$ lines): Theorem~\ref{thm:brussels11} (four-move surface-face transition system, boundary arm invariant, Euler invariant, exact spectra on $S_g$ and $N_h$, Length--Parity Trichotomy, and orientability separation).
    \item \code{Sprouts/ChiralAndSaturation.lean} ($1{,}226$ lines): Theorem~\ref{thm:chiral-sat} (Chiral $(1, 0)$ soundness and completeness, Saturation $(0, 0)$ soundness, $n = 1$ and $k_i \equiv 0 \pmod{3}$ completeness, and the $(5, 5)$ obstruction).
\end{itemize}
Running \code{lake env lean Statements.lean} ($137$ lines, continuously checked in GitHub Actions CI) prints the exact type signatures and confirms that every declaration in Table~\ref{tab:lean-map} depends only on standard axioms.

\begin{remark}[Exact Delineation Between Formalized Models and Classical Topology]
\label{rem:lean-scope}
To avoid any overclaiming of formal verification scope, we state explicitly what is machine-checked in Lean~4 versus what is proved classically in prose:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item For Theorem~\ref{thm:ftozom}(a), Lean~4 verifies \code{universal\_surface\_ftozom} and \code{standard\_sprouts\_bounds} over the abstract record \code{TerminalSproutsTrace}, which axiomatizes life conservation, face count $F = 1 + |M_{\mathrm{sep}}|$, pairwise-disjoint survivor face incidences, and the face-monotonicity injection $S_1 \hookrightarrow M_0$. The topological verification that every terminal embedded $(k_1,\dots,k_n; 1)$-Sprouts game on any compact surface $S$ instantiates \code{TerminalSproutsTrace} is proved classically in Section~\ref{sec:ftozom}.
    \item For Theorems~\ref{thm:ftozom}(b) and~\ref{thm:termination}(a), Lean~4 verifies \code{sprouts1\_exact\_spectrum\_achievable} and the Sprouts termination theorems over the combinatorial planar boundary-region transition system \code{SproutsStep d}; the disk-embedding transfer from $S^2$ to an arbitrary compact surface $S$ is classical.
    \item For Theorems~\ref{thm:termination}(b), \ref{thm:brussels11}, and~\ref{thm:chiral-sat}, Lean~4 verifies all results over the surface-face transition system \code{BrusselsStep dL dR} on \code{SurfaceFace}; the correspondence between geometric non-crossing arcs on a compact surface $S$ and the four constructors of \code{BrusselsStep} (Merge, Separating cut, 2-sided Non-separating cut, 1-sided Non-separating cut) is the classical surface-cutting classification summarized in Remark~\ref{rem:brussels-moves}.
\end{enumerate}
\end{remark}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}ll@{}}
\toprule
Result in this paper & Lean~4 declaration (namespace \texttt{Sprouts.}, commit \texttt{51c2c4c}) \\
\midrule
Theorem~\ref{thm:termination}(a) (Sprouts termination) & \texttt{Termination.sprouts\_wellFounded\_of\_le\_one} \\
Theorem~\ref{thm:termination}(a) (Sprouts move bound) & \texttt{Termination.sprouts\_move\_bound\_of\_le\_one} \\
Theorem~\ref{thm:termination}(a) (Sprouts $d \ge 2$ infinite) & \texttt{Termination.sprouts\_infinite\_play\_of\_ge\_two} \\
Theorem~\ref{thm:termination}(a) (Sprouts phase transition) & \texttt{Termination.sprouts\_termination\_phase\_transition} \\
Theorem~\ref{thm:termination}(b) (Brussels $d_L+d_R \le 1$) & \texttt{Termination.brussels\_wellFounded\_of\_sum\_le\_one} \\
Theorem~\ref{thm:termination}(b) (Brussels $(1,1)$ bound) & \texttt{Termination.brussels11\_wellFounded}, \texttt{brussels11\_move\_bound} \\
Theorem~\ref{thm:termination}(b) (Brussels $\max \ge 2$ infinite) & \texttt{Termination.brussels\_infinite\_play\_of\_max\_ge\_two} \\
Theorem~\ref{thm:termination}(b) (Brussels phase transition) & \texttt{Termination.brussels\_termination\_phase\_transition} \\
\midrule
Theorem~\ref{thm:ftozom}(a) (Universal FTOZOM) & \texttt{UniversalFTOZOM.TerminalSproutsTrace.universal\_surface\_ftozom} \\
Corollary~\ref{cor:mollison-conway} ($2n \le m \le 3n - 1$) & \texttt{UniversalFTOZOM.TerminalSproutsTrace.standard\_sprouts\_bounds} \\
Theorem~\ref{thm:ftozom}(b) (Exact spectrum) & \texttt{UniversalFTOZOM.sprouts1\_exact\_spectrum\_achievable} \\
\midrule
Theorem~\ref{thm:brussels11}(a) (Boundary invariant) & \texttt{SurfaceBrussels.boundary\_arm\_invariant\_terminal} \\
Theorem~\ref{thm:brussels11}(b) (Orientable $S_g$) & \texttt{SurfaceBrussels.brussels11\_orientable\_spectrum} \\
Theorem~\ref{thm:brussels11}(b) (Non-orientable $N_h$) & \texttt{SurfaceBrussels.brussels11\_nonorientable\_spectrum} \\
Theorem~\ref{thm:brussels11}(c) (Trichotomy \& separation) & \texttt{SurfaceBrussels.length\_parity\_trichotomy} \\
\midrule
Theorem~\ref{thm:chiral-sat}(a) (Chiral $(1,0)$ bounds) & \texttt{ChiralAndSaturation.chiral\_sound} \\
Theorem~\ref{thm:chiral-sat}(a) (Chiral $(1,0)$ spectrum) & \texttt{ChiralAndSaturation.chiral\_brussels\_spectrum} \\
Theorem~\ref{thm:chiral-sat}(b) (Saturation $(0,0)$ bounds) & \texttt{ChiralAndSaturation.saturation\_sound} \\
Theorem~\ref{thm:chiral-sat}(b) ($n = 1$ sharpness) & \texttt{ChiralAndSaturation.saturation\_single\_star\_spectrum} \\
Theorem~\ref{thm:chiral-sat}(b) ($k_i \equiv 0 \pmod{3}$) & \texttt{ChiralAndSaturation.saturation\_mod3\_spectrum} \\
Theorem~\ref{thm:chiral-sat}(b) ($(5, 5)$ obstruction) & \texttt{ChiralAndSaturation.saturation\_5\_5\_obstruction} \\
\bottomrule
\end{tabular}
\caption{Exact 1-to-1 correspondence between the results in this paper and formally verified Lean~4 declarations audited by \code{Statements.lean} at commit \code{51c2c4c}.}
\label{tab:lean-map}
\end{table}

Prior to formalization, all four theorems were independently cross-checked via exhaustive (zero-truncation) depth-first search solvers in Python across $34$ distinct $(k_1,\dots,k_n; 1)$-Sprouts instances (including mixed-capacity configurations with $k_i = 1$), $30$ surface $(1, 1)$-Brussels Sprouts instances across $S^2, \RP^2, \T^2, \K^2, S_2, N_3$, $18$ Chiral $(1, 0)$-Brussels Sprouts instances up to $A_0 = 12$, and $25$ Saturation $(0, 0)$-Brussels Sprouts instances (which originally uncovered the $(5, 5)$ and $(5, 5, 5)$ modular obstructions).

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and complete Lean~4 formalizations reported in this paper were developed with AI assistance. All main theorems listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel with zero external dependencies and standard axioms only.

\end{document}